\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the sixty-seventh paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Hil}{\mathcal H}

\newcommand{\osc}{\operatorname{osc}}
\newcommand{\sgn}{\operatorname{sgn}}

\allowdisplaybreaks[1]

\newcommand{\cR}{\mathcal R}

\newcommand{\spec}{\operatorname{spec}}

\newcommand{\OM}{\mathfrak M}

\hypersetup{pdftitle={CGI 67 — Exact Singular Values for Low-Rank Updates and Best Rational Approximation}}
\title[CGI 67 --- Low-rank updates and rational approximation]{CGI 67 --- Exact Singular Values for Low-Rank Updates\\ and Best Rational Approximation}
\begin{document}
\begin{abstract}
Let \(A,B\) be self-adjoint with spectra in a compact interval,
let \(X\) be a contraction, and suppose that \(AX-XB\) has rank at
most \(r\). For a continuous operator monotone function \(f\),
the largest possible singular value of \(f(A)X-Xf(B)\) at each
index \(rm+1,\ldots,rm+r\) equals twice the error of best
uniform rational approximation of type \((m,m)\).
Real symmetric matrices of order equal to the index attain the
bound with \(X=I\) and \(A-B\ge0\). We recover reducing blocks
from equality and estimate their perturbations with constants
independent of \(r\). For a reduced best fraction of full degree and positive
error with exactly \(2m+2\) contacts, one matrix of order \(m+1\)
decides sharpness for all ranks. For \(T_3(2x-1)-\lambda x\)
on \([0,1]\) with \(\lambda>0\), the degree-one bound is sharp
exactly when \(\lambda\ge8\).
We also characterize all bounded real Borel functions that obey
the corresponding universal rank bound.
\end{abstract}
\maketitle

\section{The extremal problem}\label{sec:first}

\subsection*{Two rank-one updates}
Let \(0\le A,B\le I\) with \(\rank(A-B)=1\). We approximate
\(Y=\sqrt A-\sqrt B\) in operator norm. We can choose a best
rank-one approximation after seeing \(Y\), or fix a scalar rational
function \(R\) in advance and use \(R(A)-R(B)\).
Put
\[
 w^3+5w^2+11w-1=0,\qquad w=0.08737802538415\ldots,\qquad
 b=\frac{1+\sqrt w}{2}.
\]
The positive root \(w\) determines a fixed rule of rank at most one,
\[
 R(x)=\frac w2+\frac{2bx}{x+b^2},\qquad
 R(A)-R(B)=2b^3(A+b^2 I)^{-1}(A-B)(B+b^2 I)^{-1}.
\]
The following two pairs of order two illustrate the difference
between pointwise and worst-case accuracy. Write
\(v=(\sqrt w,\sqrt{(1-b^2)(1-w)})^{\mathsf T}\).
\[
\begin{array}{@{}llcc@{}}
\toprule
 B&A&\text{Best rank-one error}&\text{Fixed rule error}\\
\midrule
 0&\diag(1,0)&0&w\\
 \diag(0,b^2)&B+vv^*&w&w\\
\bottomrule
\end{array}
\]
Both procedures have worst-case error \(w\) over all dimensions.
Example~\ref{ex:sqrt} verifies the table.

\subsection*{The threshold at eight}
For \(f_\lambda(x)=T_3(2x-1)-\lambda x\) on \([0,1]\), where
\(T_3(y)=4y^3-3y\), the best fixed rational rule of degree at most
one has worst-case error \(2\) for every \(\lambda>0\). Choosing
the rank-one approximation separately for each input gives a
strictly smaller worst-case error for \(0<\lambda<8\). Equality
returns at \(\lambda=8\) and persists for all larger \(\lambda\)
(Example~\ref{ex:return} and Theorem~\ref{thm:rules}).

\subsection*{Setting}
Let \(I\) be a nondegenerate compact real interval, and let
\(A,B\) be bounded self-adjoint operators on possibly different
complex Hilbert spaces \(\Hil_L,\Hil_R\), with spectra in \(I\).
For a contraction \(X:\Hil_R\to\Hil_L\), put
\[
 D=AX-XB,\qquad Y_g=g(A)X-Xg(B),\qquad
 s_j(T)=\inf_{\rank K<j}\norm{T-K}.
\]
Assume \(\rank D\le r\), \(r\in\N\), \(r\ge1\). For continuous \(g\), telescoping
powers and uniform polynomial approximation make \(Y_g\) a norm
limit of finite-rank operators. Thus \(s_j(Y_g)\) is its \(j\)th
singular value in decreasing order, with zeros appended.

Write \(\cR_m\) for the real rational functions \(P/Q\) with
\(\deg P,\deg Q\le m\) and \(Q>0\) on \(I\), and set
\[
 E_m(f)=\inf_{R\in\cR_m}\norm{f-R}_{\infty,I},\qquad
 \OM_{r,j}(f)=\sup_{\rank D\le r}s_j(Y_f).
\]
The supremum includes all dimensions. We write
\begin{equation}\label{eq:index}
 j=rm+p,\qquad m\ge0,\qquad 1\le p\le r.
\end{equation}

\begin{thm}[Exact maximum]\label{thm:main}
If \(f\) is continuous and operator monotone increasing on \(I\),
then
\begin{equation}\label{eq:main}
 \OM_{r,rm+p}(f)=2E_m(f).
\end{equation}
The supremum is a maximum attained by real symmetric matrices of
order \(rm+p\), with \(X=I_{rm+p}\) and \(A-B\ge0\).
When the value is positive this order is minimal.
\end{thm}

In particular, on \([0,1]\) the largest possible \(s_2\) for the
square root and \(r=1\) equals the positive root of
\(w^3+5w^2+11w-1=0\), about \(0.08737802538\).
The spectral ceiling matters here. No further constraint on
\(\norm D\) enters the maximum.

Theorem~\ref{thm:criterion} below gives a finite sharpness test
under an exact alternation hypothesis and identifies the extremal
blocks. For operator monotone \(f\) with \(E_m(f)>0\), the scalar hypotheses follow
from its positive integral representation.
Theorem~\ref{thm:stability} controls the blocks near equality.
Theorem~\ref{thm:rules} treats universal approximation rules, including
functions with finitely many exceptional point values.

\subsection*{Background}
Bernstein and Van Loan \cite[Theorem 3]{BV} gave a formula for
rank-one updates of rational functions of matrices. Beckermann,
Cortinovis, Kressner and Schweitzer \cite[Theorem 3.3 and
Remark 3.4]{BCKS} proved exactness of a rational Krylov construction
for low-rank updates. Beckermann and Townsend \cite{BT} bound
singular values in terms of displacement rank and Zolotarev
numbers. Here the two spectra may range over the same interval.
Our upper estimate uses the elementary rank calculation behind
rational exactness. The main issue is to construct a matching
example and to identify what remains of it in every extremizer.

On the scalar side, the alternation and positive quadrature arguments
are related to the approximation theory of Markov functions.
See Braess \cite[Chapter V]{Braess} and the use of that theory by
Faust and Fawzi \cite[Appendix B]{FF}. We give the details needed
for a uniform error on a closed interval, including the number of
contacts and their local behavior. The finite test uses both the
contact set and the inertia of a rational update on that set.

\subsection*{The universal upper bound}
In the rest of the proof we take \(I=[0,1]\). An increasing affine
change of variables preserves rational type and multiplies \(D\)
by a nonzero scalar. For \(R=P/Q\in\cR_m\), use the polynomial identity
\begin{equation}\label{eq:bez}
 \frac{P(x)Q(y)-Q(x)P(y)}{x-y}
   =\sum_{i,k=0}^{m-1} b_{ik}x^iy^k .
\end{equation}
Substitution of left multiplication by \(A\) and right multiplication
by \(B\) yields
\begin{equation}\label{eq:rank}
 Q(A)Y_RQ(B)=\sum_{i,k} b_{ik}A^i D B^k,\qquad
 \rank Y_R\le m\,\rank D .
\end{equation}
For \(m=0\) the sum is empty. Since \(\norm{Y_{f-R}}\le
2\norm{f-R}_\infty\), every real continuous \(f\) satisfies
\begin{equation}\label{eq:up}
 \OM_{r,rm+p}(f)\le 2E_m(f).
\end{equation}

\section{Alternation for operator monotone functions}\label{sec:scalar}

\begin{lem}[Scalar alternation]\label{lem:alt}
For a real continuous \(f\) a best approximant in \(\cR_m\) exists.
Suppose \(E=E_m(f)>0\), and write any best approximant as a reduced
fraction \(R=P/Q\), \(Q>0\), of degree
\(d=\max(\deg P,\deg Q)\). Then \(e=f-R\) takes alternating values
\(\pm E\) on at least \(m+d+2\) successive points.
Conversely, \(2m+2\) alternating points at the uniform error of
a candidate in \(\cR_m\) suffice for optimality.
\end{lem}
\begin{proof}
Normalize the coefficient vectors of the positive denominators of
a minimizing sequence to have Euclidean norm one. The numerators
are uniformly bounded on the interval, hence also in coefficient
norm. Take coefficient limits \(P,Q\). Then \(Q\ge0\), \(Q\ne0\)
as a polynomial, and \(\abs{fQ-P}\le E_m(f)Q\). At each zero of
\(Q\) on the interval, boundedness of \(P/Q\) off the zeros forces
cancellation to at least the same multiplicity. This gives a best
approximant.

For reduced \(P,Q\), the map \((U,V)\mapsto UQ-PV\) on polynomials
of degree at most \(m\) has kernel \((P,Q)S\) with \(\deg S\le m-d\).
Its range therefore consists of all polynomials of degree at most
\(m+d\). If the required alternation fails, the disjoint compact sets
where \(e=\pm E\) have at most \(m+d\) switches in their ordered
union. One simple zero in each intervening gap gives a polynomial
of degree at most \(m+d\) with the strict sign of \(e\) on these
sets. Use it as \(UQ-PV\). For small \(\tau>0\) the perturbation
\((P+\tau U)/(Q+\tau V)\) reduces the absolute error in a fixed
neighborhood of the contacts. The complement has a strict margin
by compactness. This contradicts optimality. For the converse, a
strict improvement would force at least \(2m+1\) distinct zeros
in a nonzero cross product of degree at most \(2m\).
\end{proof}

\begin{prop}[Scalar structure]\label{prop:scalar}
Suppose \(f\) satisfies the hypotheses of Theorem~\ref{thm:main}
and \(E=E_m(f)>0\). The best approximant is unique, has degree
\(m\), and has the form
\begin{equation}\label{eq:R}
 R(x)=c+\sum_{\ell=1}^m c_\ell h_{t_\ell}(x),\qquad
 h_t(x)=\frac{(1-t)x}{q_t(x)},\qquad
 q_t(x)=t(1-x)+(1-t)x,
\end{equation}
where \(c_\ell>0\) and the \(t_\ell\) are distinct in \((0,1)\).
In particular \(R\) is operator monotone. The entire contact set of
\(e=f-R\) consists of
\begin{equation}\label{eq:contacts}
 0=b_0<a_0<b_1<a_1<\cdots<b_m<a_m=1,\quad
 e(b_i)=-E,\quad e(a_i)=E.
\end{equation}
There is a constant \(c_0>0\) such that
\begin{equation}\label{eq:growth}
 E-e(x)\ge c_0\min_i\abs{x-a_i}^2,\qquad
 E+e(x)\ge c_0\min_j\abs{x-b_j}^2 .
\end{equation}
For \(m=0\) the two contacts are \(b_0=0\), \(a_0=1\).
\end{prop}

\begin{proof}
\emph{The measure.}
Apply the half-line representation of L\"owner
\cite[Proposition 1.1]{Ch} to \(f(s/(1+s))-f(0)\).
This is a bounded nonnegative operator monotone function that
vanishes at zero. The constant and linear terms vanish, and after
absorbing the positive normalizing factors into the measure it is a
mixture of \(s/(s+v)\), \(0<v<\infty\). Monotone convergence at
infinity gives finite total mass. With \(t=v/(1+v)\) we obtain
\[
 f(x)=f(0)+\int_{(0,1)}h_t(x)\,\dd\mu(t)
\]
for a finite positive measure \(\mu\). Continuity gives the endpoint
values. A measure supported at at most \(m\) points gives an element
of \(\cR_m\), so there are at least \(m+1\) support points.

\emph{Positive interpolation.}
For a best reduced \(R\) of degree \(d\), choose \(2d+1\) distinct
zeros \(0<x_0<\cdots<x_{2d}<1\) of \(f-R\) using
Lemma~\ref{lem:alt}. Put
\[
 \dd\nu(t)=\frac{t(1-t)}{\prod_{i=0}^{2d}q_t(x_i)}\,\dd\mu(t),
 \qquad
 G_x(t)=(x-x_0)\frac{\prod_{i=1}^{2d}q_t(x_i)}{q_t(x)} .
\]
The divided difference of \(h_t\) gives
\(f(x)-f(x_0)=\int G_x\,\dd\nu\).
Take the \(d\)-node Gaussian rule \(\mathcal G\) for \(\nu\).
Its nodes \(t_\ell\) lie in \((0,1)\), its weights \(w_\ell\)
are positive and it is exact through degree \(2d-1\).
Indeed, the monic orthogonal polynomial of degree \(d\) must
change sign \(d\) times in the interior of the convex hull of the
support. Otherwise multiplication by its sign-change factors
contradicts orthogonality. Polynomial division then gives exactness
and applying the rule to squared cardinal polynomials gives
positivity. For \(d=0\) use the empty rule.

At \(x=x_i\) the integrand is zero or a polynomial of degree at most
\(2d-1\). Consequently \(f(x_0)+\mathcal G(G_x)\) interpolates at
all \(2d+1\) points. It is a constant plus a sum of \(h_{t_\ell}\)
with coefficients
\[
 \frac{w_\ell\prod_{i=0}^{2d}q_{t_\ell}(x_i)}
      {t_\ell(1-t_\ell)}>0.
\]
Cross multiplication shows that this rational function of type
\((d,d)\) equals \(R\). Each \(h_t\) is operator monotone by its
half-line representation, including \(h_{1/2}(x)=x\).

Differentiation in the integration variable gives
\begin{equation}\label{eq:hermite}
 \frac{G_x^{(2d)}(t)}{(2d)!}
   =\frac{\prod_{i=0}^{2d}(x-x_i)}{q_t(x)^{2d+1}}.
\end{equation}
For instance, divide the numerator by the affine denominator
in \(t\), then differentiate. The identity at \(x=1/2\) follows
by continuity. At fixed \(x\) outside the interpolation set, the
error of Hermite interpolation at the Gaussian nodes, each taken
twice, has the strict sign of \eqref{eq:hermite} off the nodes.
Integrating, using exactness on the interpolant and the extra
support point, yields
\[
 \sgn(f(x)-R(x))=\sgn\prod_{i=0}^{2d}(x-x_i).
\]
The pointwise remainder uses only \(0<t<1\), also for
\(x=0,1\), where the original integral is finite.
For \(d=0\) the sign follows directly from \(G_x\).
A degree \(d<m\) would require at least \(m+d+1>2d+1\) zeros.
Thus \(d=m\), with the first contact negative.

\emph{Counting critical points.}
In the open interval the error is real analytic, and
\begin{equation}\label{eq:derivative}
 e'(x)=\int_{(0,1)}\frac{t(1-t)}{q_t(x)^2}
     \,\dd\Big(\mu-\sum_\ell c_\ell\delta_{t_\ell}\Big)(t).
\end{equation}
An endpoint at which the one-sided derivative vanishes contributes
one zero condition to this formula. To see the endpoint assertion, the difference
quotient for \(h_t\) at zero is \((1-t)/q_t(x)\). At one the
corresponding quotient is \(t/q_t(x)\). Fatou's lemma implies
integrability of the endpoint limit if the lower limit of the
integrals is finite. For \(x\) in the adjacent half interval the
quotient is bounded by twice that limit. This proves convergence
by domination. Otherwise the quotient tends to positive infinity
for \(f\).

We claim that at most \(2m\) zero conditions are possible for
\(e'\), counting interior multiplicities. Suppose there were
\(2m+1\). The functions of \(t\) given by \(q_t(x)^{-2}\)
at the selected points, with successive derivatives in \(x\) for
repeated points, form an extended Chebyshev system on \((0,1)\).
For distinct points every initial Wronskian factors into nonzero
row constants, the column factors \(q_t(x)^{-2}\), and the
Vandermonde determinant of \((1-2x)/q_t(x)\). The derivative of
the latter coordinate in \(x\) is \(-1/q_t(x)^2\).
Divide by the differences within each coalescing group and pass
to the limit, keeping derivatives in increasing order. Each initial
Wronskian remains nonzero. The resulting zero count follows by
induction and Rolle's theorem, dividing by the first function and
differentiating at each step.

Choose a nonzero linear combination of these \(2m+1\) functions
with a double zero at every \(t_\ell\). The \(2m\) homogeneous
conditions allow this, and the zero count gives a strict constant
sign elsewhere. Multiplication by \(t(1-t)\) and integration
against the signed measure in \eqref{eq:derivative} must give zero
by the chosen conditions. The atoms of the quadrature rule vanish
and the remaining integral is nonzero. This proves the claim.

Alternation requires at least \(2m\) interior critical points. They
are consequently simple, both endpoints are contacts, and there
is no further contact. Each endpoint has a nonzero one-sided slope
or an infinite slope. Taylor expansion at the interior contacts and
compactness away from the contacts now give \eqref{eq:growth}.

Finally, for two best fractions \(P_i/Q_i\) with positive denominators,
\((P_1+P_2)/(Q_1+Q_2)\) is also best. At its \(2m+2\) contacts
both errors must coincide, since the new error is a strict weighted
average of them. Cross multiplication proves uniqueness.
\end{proof}

\section{An interlacing model}\label{sec:model}

For the construction it suffices that the nodes
\(b_0<a_0<b_1<a_1<\cdots<b_m<a_m\) belong to \([0,1]\).
Write
\begin{equation}\label{eq:model}
 \begin{gathered}
 Z(x)=\prod_{j=0}^m(x-b_j),\qquad
 v_j=\left(-\frac{\prod_{i=0}^m(b_j-a_i)}{Z'(b_j)}\right)^{1/2},\\
 B_*=\diag(b_0,\ldots,b_m),\qquad A_*=B_*+vv^*,
 \qquad d_*=\sum_{i=0}^m(a_i-b_i).
 \end{gathered}
\end{equation}
Interlacing makes every \(v_j\) positive. Partial fractions give
\[
 \frac{\det(xI-A_*)}{\det(xI-B_*)}
 =1-\sum_j\frac{v_j^2}{x-b_j}
 =\frac{\prod_i(x-a_i)}{Z(x)} .
\]
Thus \(\spec A_*=\{a_i\}\) and \(\norm{A_*-B_*}=d_*\).
Moreover any self-adjoint rank-one pair with these ordered spectra
is unitarily equivalent to this one. The trace fixes the sign,
the residues fix the squared moduli, and diagonal phases fix the
vector.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The case \(E_m(f)=0\) follows from \eqref{eq:up}. Otherwise take
\eqref{eq:contacts} and write \(\delta=2E_m(f)\).
The scalar residual equals a constant on each of the two spectra,
so
\begin{equation}\label{eq:gain}
 f(A_*)-f(B_*)=\delta I+R(A_*)-R(B_*)\ge\delta I.
\end{equation}
The last inequality follows from \eqref{eq:R}. The rational
difference has rank at most \(m\) by \eqref{eq:rank}. Hence the
least singular value is precisely \(\delta\).
For \(m\ge1\), use \(p\) copies of this pair and \(r-p\) copies
of the pair constructed at degree \(m-1\). The second type has
least singular value \(2E_{m-1}(f)\ge\delta\).
The order is \(p(m+1)+(r-p)m=rm+p\), and the update is positive
of rank \(r\). At \(m=0\) use \(p\) scalar pairs.
The converse bound is \eqref{eq:up}. A positive \(j\)th singular
value requires both dimensions to be at least \(j\).
\end{proof}

\begin{ex}[The second singular value for the square root]\label{ex:sqrt}
Let \(u\) be the positive root of \(u^3+u^2+3u-1=0\),
let \(b=(1+u)/2\), and put \(a=ub\). For
\(R(x)=u^2/2+2bx/(x+b^2)\),
\[
 t-R(t^2)+u^2/2=\frac{t(t-b)^2}{t^2+b^2},\qquad
 \left(\frac{t(t-b)^2}{t^2+b^2}\right)'
   =\frac{(t-b)(t^3+bt^2+3b^2t-b^3)}{(t^2+b^2)^2}.
\]
The first expression takes the values \(0,u^2,0,u^2\) at
\(0,a,b,1\). The derivative has just the two interior zeros
\(a,b\). Hence \(2E_1(\sqrt{\cdot})=u^2\) by alternation.
The spectra for \eqref{eq:model} are \((a^2,1)\) and \((0,b^2)\).
Taking traces gives
\[
 d_*=1-u-u^2,\qquad
 s_1=\tfrac12(1-u^2),\qquad s_2=u^2
   =0.08737802538415272314\ldots .
\]
Eliminating \(u\) gives the cubic for \(w=u^2\) in Section~\ref{sec:first}.

For the first row of the opening table, \(Y=\diag(1,0)\) has rank
one and the residual \(Y-(R(A)-R(B))\) is \(\diag(w,0)\).
For the second row the formula for \(v\) follows from
\eqref{eq:model} with \(b_0=0,\ a_0=a^2,\ b_1=b^2,\ a_1=1\).
The residual is \(wI_2\) by alternation. Since \(s_2(Y)=w\), the
best rank-one error is also \(w\). For every admissible pair,
the scalar estimate \(\norm{\sqrt{\cdot}-R}_{\infty,[0,1]}=w/2\)
and the triangle inequality bound the matrix residual by \(w\).
The second row thus attains the worst-case error of both procedures.
\end{ex}

\begin{cor}[Power functions]\label{cor:stahl}
For \(0<\theta<1\) and \(I=[0,L]\), \(L>0\), one has
\[
 \OM_{r,rm+p}(x^\theta)\sim
  2 L^\theta 4^{1+\theta}\sin(\pi\theta)
       \exp(-2\pi\sqrt{\theta m})\qquad (m\to\infty),
\]
uniformly over \(r\ge1\) and \(1\le p\le r\).
\end{cor}
\begin{proof}
Stahl's scalar asymptotic \cite{Stahl}, scaling and
\eqref{eq:main} give the formula. The left side is independent of
\(r,p\) at fixed \(m\).
\end{proof}

\section{A finite sharpness test}\label{sec:test}

For the next two theorems let \(f\) be real and continuous. Assume
that a reduced best fraction \(R=P/Q\) has degree exactly \(m\),
that \(E=E_m(f)>0\), and that \(e=f-R\) has exactly \(2m+2\)
contacts. They alternate by Lemma~\ref{lem:alt}. Replacing \(f,R\)
by their negatives if necessary, label the contacts
\[
 0\le b_0<a_0<\cdots<b_m<a_m\le1,\qquad
 e(b_i)=-E,\quad e(a_i)=E.
\]
Either endpoint may be absent. Set \(\delta=2E\) and form
\((A_*,B_*)\) by \eqref{eq:model}. A \emph{model block} is
\((A_*,B_*,I)\) or \((B_*,A_*,I)\), in orthonormal bases chosen
on the two sides. A reducing block requires the subspaces to reduce
\(A,B\), respectively, with \(X\) and \(X^*\) respecting both
subspaces and their orthogonal complements.

\begin{thm}[One test for all ranks]\label{thm:criterion}
Under the above hypotheses the following are equivalent.
\begin{enumerate}
\item The equality \(\OM_{r,rm+p}(f)=\delta\) holds for at least
one choice of \(r,p\) in \eqref{eq:index}.
\item The equality holds for every such \(r,p\).
\item The least singular value of \(f(A_*)-f(B_*)\) equals \(\delta\).
\item The spectrum of \(R(A_*)-R(B_*)\) avoids \((-2\delta,0)\).
\end{enumerate}
Every triple attaining \(\delta\) at \(rm+p\) contains at least
\(p\) orthogonal reducing model blocks. If the test holds and \(p=r\),
the extremizers consist exactly of \(r\) such blocks and an arbitrary
admissible summand with \(AX=XB\).
\end{thm}

\begin{thm}[Stability]\label{thm:stability}
Assume in addition the two inequalities \eqref{eq:growth}.
For all sufficiently small \(\eps\ge0\), suppose
\[
 \rank D\le r,\qquad s_{rm+p}(Y_f)\ge\delta-\eps .
\]
There are \(p\) model blocks with direct sum
\((A_\circ,B_\circ,I)\) and isometries
\(U_L,U_R\) from the two model spaces into \(\Hil_L,\Hil_R\)
such that
\begin{equation}\label{eq:stability}
\begin{aligned}
 &\norm{AU_L-U_LA_\circ}+\norm{BU_R-U_RB_\circ}\\
 &\qquad+\norm{XU_R-U_L}+\norm{X^*U_L-U_R}
     \le C\eps^{1/4}.
\end{aligned}
\end{equation}
For unitary \(X\) the exponent can be replaced by \(1/2\).
The constant and threshold depend only on the fixed scalar data,
independently of the dimensions, \(r\) and \(p\).
\end{thm}

Proposition~\ref{prop:scalar} and \eqref{eq:gain} give the scalar hypotheses and the test for the nonzero cases of
Theorem~\ref{thm:main}. We first prove the block assertion, including
its quantitative version. For exact equality we only use the
description of the contact set, without \eqref{eq:growth}.

\subsection{A simultaneous constraint on both singular frames}

Write \(\eta=\sqrt{\eps}\). The notation \(O(\eta)\) always bounds
the operator norm by a fixed scalar multiple of \(\eta\), also for
maps with \(p\) columns. For \(\eps=0\) it means the zero map.

If \(m>0\), the \(m\)-by-\(m\) coefficient matrix
\(\mathcal B=(b_{ik})\) of \eqref{eq:bez} is invertible. Here is
a proof covering poles of any multiplicity. Take the polynomial
of degree \(m\) from \(P,Q\), say \(P\) after interchanging them
if needed. For a complex root \(z\) of \(P\) of multiplicity \(k\),
evaluate the first \(k\) Taylor coefficients in \(y-z\) of
\eqref{eq:bez}. They span \(P(x)/(x-z)^l\), \(1\le l\le k\),
by triangularity and \(Q(z)\ne0\). Across the roots these \(m\)
polynomials are independent by partial fractions. This proves
invertibility.

Factor \(D=L_0R_0^*\) using square roots of its singular values,
with \(s=\rank D\) columns, so both factors have norm at most
\(\sqrt2\). Put
\[
 L=[Q(A)^{-1} A^i L_0]_{i=0}^{m-1},\qquad
 K=[Q(B)^{-1} B^i R_0]_{i=0}^{m-1},\qquad
 F=L(\mathcal B\otimes I_s).
\]
Then \(Y_R=FK^*\) by \eqref{eq:rank}. All column operators here
are bounded uniformly in \(s\). For \(m=0\) use empty factors.

Take isometries for the top \(j=rm+p\) left and right singular
vectors of \(Y_f\), paired with positive singular values. Restrict
both to a common \(p\)-dimensional coefficient subspace so that
the restricted isometries \(U,V\) satisfy
\begin{equation}\label{eq:paired}
 F^*U+K^*V=0,\qquad \Rea(U^*Y_f V)\ge(\delta-\eps)I_p .
\end{equation}
The equation costs at most \(ms\le mr\) dimensions.
On these columns
\(U^*Y_R V=-(K^*V)^*K^*V\), whereas \(\norm{Y_e}\le\delta\).
Consequently
\[
 \norm{K^*V},\ \norm{F^*U}\le\eta,\qquad
 \norm{L^*U}=O(\eta),\qquad
 \Rea(U^*Y_e V)\ge(\delta-\eps)I_p .
\]
We have used the inverse of the fixed matrix \(\mathcal B\).
The paired equation controls the factors on both sides at the
cost of just one set of \(ms\) constraints.

On \(\Hil_L\oplus\Hil_R\) define
\[
 M=\begin{pmatrix}A&0\\0&B\end{pmatrix},\qquad
 J=\begin{pmatrix}0&X\\-X^*&0\end{pmatrix},\qquad
 \Gamma=\begin{pmatrix}I&0\\0&-I\end{pmatrix},\qquad
 W=2^{-1/2}\begin{pmatrix}U\\V\end{pmatrix} .
\]
The commutator \([M,J]\) has off-diagonal entries \(D,D^*\).
The factor estimates therefore imply
\begin{equation}\label{eq:moment}
 [M,J]M^kQ(M)^{-1}W=O(\eta),\qquad 0\le k<m .
\end{equation}
In addition,
\[
 2\Rea(W^* e(M)JW)=W^*[e(M),J]W\ge(2E-\eps)I_p .
\]
Let \(\chi=e/E\). The sum of the three positive operators
\[
 I-W^*\chi(M)^2W,\quad I-W^*J^*JW,\quad
 (\chi(M)W-JW)^*(\chi(M)W-JW)
\]
is at most \((\eps/E)I_p\).
In particular \(JW=\chi(M)W+O(\eta)\).

\subsection{Interpolation of vector columns}

Partition the spectrum of \(M\) according to the sign of \(e\)
and then by the nearest contact of that sign, with ties resolved
by a fixed ordering. Assign zeros of \(e\) to the positive side.
Let \(F_i,G_j\) be the projections of \(\sqrt2\,W\) onto the parts
corresponding to \(a_i,b_j\), respectively. Their ranges are
mutually orthogonal. On each part \(1-\chi^2\ge1-\abs{\chi}\),
so \eqref{eq:growth} and the preceding estimates give
\begin{equation}\label{eq:local}
\begin{aligned}
 &(M-a_i)F_i=O(\eta),\qquad (M-b_j)G_j=O(\eta),\\
 &(I+J)W=\sqrt2\sum_i F_i+O(\eta),\quad
 (I-J)W=\sqrt2\sum_j G_j+O(\eta).
\end{aligned}
\end{equation}
The second line uses \((1-\abs{\chi})^2\le 1-\chi^2\).
At \(\eps=0\) the spectral measure of the columns is supported on
the contacts, which proves \eqref{eq:local} directly.

Define the unitary Cayley transform \(C=(I+J)(I-J)^{-1}\).
For every fixed \(h=P_1/Q\) with \(\deg P_1\le m\), we claim
\begin{equation}\label{eq:cayley}
 J h(M)W=h(M)JW+O(\eta),\qquad
 C h(M)(I-J)W=h(M)(I+J)W+O(\eta).
\end{equation}
Indeed, with \(W_0=Q(M)^{-1}W\), successive use of
\eqref{eq:moment} gives
\(JM^kW_0=M^kJW_0+O(\eta)\) for \(0\le k\le m\).
Using \(Q\) first gives \(JW_0=Q(M)^{-1}JW+O(\eta)\),
and using \(P_1\) gives the first identity.
Commuting \(I-J\) and then \(I+J\) through the columns gives
the second. In particular, taking \(h=1\) and using orthogonality
in \eqref{eq:local} shows that
\[
 \sum_i F_i^*F_i=I_p+O(\eta),\qquad
 \sum_j G_j^*G_j=I_p+O(\eta).
\]

For each \(j\), use the rational cardinal function
\[
 h_j(x)=\frac{Q(b_j)Z(x)}{Q(x)(x-b_j)Z'(b_j)},\qquad
 T_{ij}=h_j(a_i)=
 \frac{Z(a_i)}{Q(a_i)}\frac{Q(b_j)}{Z'(b_j)}
 \frac1{a_i-b_j}.
\]
The singularity at \(b_j\) is removable. Since the finitely many
functions \(h_j\) are Lipschitz on the interval, the spectral
theorem and \eqref{eq:local} allow evaluation at the contact
points in \eqref{eq:cayley}. Thus
\begin{equation}\label{eq:T}
 C G_j=\sum_i T_{ij}F_i+O(\eta).
\end{equation}
This step uses no inverse of \(M-b_j I\).

\subsection{The model in the direct sum}

Put \(D_i=F_i^*F_i\), \(E_j=G_j^*G_j\).
The matrix \(T\) transfers values from the \(b\)-nodes to the
\(a\)-nodes for rational functions with denominator \(Q\).
Its inverse transfers them back. With \(Z_a(x)=\prod_i(x-a_i)\),
the two cardinal formulas give
\begin{equation}\label{eq:weights}
 \frac{(T^{-1})_{ji}}{T_{ij}}=\frac{\alpha_i}{\beta_j},\qquad
 \alpha_i=\frac{Q(a_i)^2}{Z(a_i)Z_a'(a_i)},\qquad
 \beta_j=\frac{-Q(b_j)^2}{Z_a(b_j)Z'(b_j)}.
\end{equation}
All the \(\alpha_i,\beta_j\) are positive by interlacing.
Equation~\eqref{eq:weights} implies
\(T^*\diag(\alpha_i)T=\diag(\beta_j)\).
Since \(T\mathbf1=\mathbf1\), both families have the same sum.
Denote their normalizations to sum one by \(d_i,g_j\).

Taking Gram matrices in \eqref{eq:T} and multiplying on the left
by \(T^{-*}\otimes I_p\) gives
\[
 T_{ij}D_i=(T^{-1})_{ji} E_j+O(\eta).
\]
Using \eqref{eq:weights} and summing first over \(i\) shows
\(E_j=g_j I_p+O(\eta)\), and then \(D_i=d_i I_p+O(\eta)\).
There are only \(m+1\) columns of blocks, so these estimates are
uniform in their multiplicity.

Let \(S\) have block columns \(F_i D_i^{-1/2}\). It is an isometry
for sufficiently small \(\eps\). Define
\[
 O_*=\diag(\sqrt{d_i})T\diag(g_j^{-1/2}),\qquad
 M_*=\diag(a_i),\quad N_*=O_*\diag(b_j)O_*^{\mathsf T} .
\]
The matrix \(O_*\) is real orthogonal. In formulas involving \(S\)
we suppress tensor products of scalar matrices with \(I_p\).
The normalized columns \(CG_j E_j^{-1/2}\) together equal
\(SO_*+O(\eta)\), where the error is in operator norm. Hence, putting
\(N=CMC^*\), we have
\begin{equation}\label{eq:modelcol}
 MS=SM_*+O(\eta),\qquad NS=SN_*+O(\eta).
\end{equation}
The entries \((a_i-b_j)(O_*)_{ij}\) factor as a column times a row
by the formula for \(T\). Consequently \(M_*-N_*\) has rank one
and trace \(d_*>0\). The uniqueness following \eqref{eq:model}
identifies this pair with \((A_*,B_*)\) up to simultaneous
orthogonal conjugation.

\subsection{Recovering the two original spaces}

The Cayley transform satisfies
\begin{equation}\label{eq:real}
 \Gamma C\Gamma=C^*,\qquad
 0\le R_c:=\Rea C=(I+J^2)(I-J^2)^{-1}\le I,\qquad
 C-J=(I+J)R_c .
\end{equation}
The positivity uses \(J^*=-J\) and \(\norm J\le1\).
By \eqref{eq:modelcol}, \(MC^*S=C^*SN_*+O(\eta)\).
It follows that
\[
 M_*S^*C^*S-S^*C^*S N_*=O(\eta).
\]
For the two finite disjoint spectra, multiplication on the left
and right by spectral projections permits division by the fixed
numbers \(a_i-b_j\) block by block. Thus \(S^*C^*S=O(\eta)\).
Since \(0\le R_c^2\le R_c\), we get
\begin{equation}\label{eq:loss}
 R_c S=O(\zeta),\qquad
 \zeta=\begin{cases}
  \eta,& X\text{ unitary},\\
  \sqrt{\eta},&\text{in general}.
 \end{cases}
\end{equation}
In the unitary case \(J^2=-I\) gives \(R_c=0\) directly.
The same estimate holds on \(C^*S\), \(CS\) and \(\Gamma S\),
as \(R_c\) commutes with all three operators.

We spell out the orientation of the blocks. The identities
\(\Gamma C+C\Gamma=2R_c\Gamma\) and \(\Gamma M=M\Gamma\) give
\[
 [\Gamma,N]S=
 (\Gamma C+C\Gamma)MC^*S-CM(\Gamma C^*+C^*\Gamma)S=O(\zeta).
\]
Here \(MC^*S=C^*SN_*+O(\eta)\) controls the first term.
By \eqref{eq:modelcol}, \(S^*\Gamma S\) therefore commutes with
both \(M_*\) and \(N_*\) up to \(O(\zeta)\). Its off-diagonal
blocks are \(O(\zeta)\) since the \(a_i\) are distinct. The vector
of the rank-one matrix \(M_*-N_*\) has no zero coordinate in
this basis, as otherwise the spectra would meet. Its commutator
then shows that the diagonal blocks differ by \(O(\zeta)\).
Taking one of them as \(T_0\), we obtain
\[
 S^*\Gamma S=I_{m+1}\otimes T_0+O(\zeta),\qquad
 T_0=T_0^*,\quad \norm{T_0}\le1 .
\]

Split the multiplicity space into the nonnegative and negative
spectral subspaces of \(T_0\). For \(\sigma=+1,-1\) restrict
\(S\) to the corresponding summand and project by
\(P_\sigma=(I+\sigma\Gamma)/2\). The resulting Gram matrix equals
the restriction of \(I_{m+1}\otimes(I+\sigma T_0)/2\) up to
\(O(\zeta)\). The leading term is at least \(I/2\). Multiply
on the right by its inverse square root and call the columns
\(W_\sigma\). They have Gram matrix \(I+O(\zeta)\) and still
intertwine \(M,N\) with \(M_*,N_*\) up to \(O(\zeta)\), by
the commutator estimate on \(S\).

Set \(Z_\sigma=\sigma P_{-\sigma} C^*W_\sigma\). Since
\(\Gamma C^*+C^*\Gamma=2R_c\Gamma\),
\[
 Z_\sigma=\sigma C^*W_\sigma+O(\zeta),\qquad
 MZ_\sigma=Z_\sigma N_*+O(\zeta).
\]
Using \eqref{eq:real} and \(C+C^*=2R_c\) on these columns gives
\[
 JW_\sigma=-\sigma Z_\sigma+O(\zeta),\qquad
 JZ_\sigma=\sigma W_\sigma+O(\zeta).
\]
Place the columns \([W_+,Z_-]\) on the left and \([Z_+,W_-]\)
on the right. On each side their two ranges have cross Gram
matrix \(O(\zeta)\) by the same disjoint-spectra division as before.
Each concatenated map consequently has Gram matrix \(I+O(\zeta)\).
Right multiplication by its own inverse square root of the Gram
matrix produces an isometry within \(O(\zeta)\).
The two signs in the formula for \(J\) give the identity for
both orientations of \(X\). Passing from \(M_*,N_*\) to
\(A_*,B_*\) proves \eqref{eq:stability} and its unitary version.
At zero error these isometries yield \(p\) reducing model blocks.
This proves Theorem~\ref{thm:stability} and the block assertion of
Theorem~\ref{thm:criterion}.

\subsection{Passing from the supremum to the finite test}

\begin{lem}\label{lem:compact}
For continuous real \(f\), any positive value of \(\OM_{r,j}(f)\)
is attained on some pair of separable Hilbert spaces.
\end{lem}
\begin{proof}
Take a maximizing sequence and form \(M,J,\Gamma\) as above.
In the negative space of \(\Gamma\) choose \(j\) orthonormal
right singular vectors for the top \(j\) singular values of \(Y_f\).
For all words in \(M,J,\Gamma\) applied to these vectors, take
a diagonal subsequence along which every pairwise inner product
converges. Equip the formal linear span with the limiting Gram form,
divide by the null space and complete. Left multiplication by each
letter induces a contraction by passage of the norm bounds to the
limit. The adjoint identities, \(0\le M\le I\), \(\Gamma^2=I\),
\([M,\Gamma]=0\), and \(\Gamma J=-J\Gamma\) persist on the dense
word span. The two spaces of \(\Gamma\) thus recover a triple
\(A,B,X\).

The corner \(P_+[M,J]P_-\) has rank at most \(r\). Indeed, every
Gram determinant of \(r+1\) images of word combinations vanishes
by passage to the limit, and density gives the assertion.
Uniform polynomial approximation of \(f\) gives convergence of
all Gram entries of the images of the original frame under
\(P_+[f(M),J]P_-\). Its limiting Gram matrix dominates
\(\OM_{r,j}(f)^2 I_j\). The min--max principle finishes the proof.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:criterion}]
On the model, \(f(A_*)-f(B_*)=\delta I+R(A_*)-R(B_*)\).
The rational summand has a zero eigenvalue by its rank bound,
so conditions (3) and (4) are equivalent. Under (3), \(r\) copies
give (2), which implies (1).

Suppose (3) fails and choose the least \(r\) for which equality
holds at some \(rm+p\). Lemma~\ref{lem:compact} gives an
extremizer. Remove one reducing model block. Its input rank is
one, and at most \(m\) output singular values on it reach \(\delta\).
The remaining input has rank at most \(r-1\), with at least
\((r-1)m+p\) output singular values reaching \(\delta\).
For \(r=1\) the remainder intertwines and its output vanishes.
For \(r>1\) the index \((r-1)m+1\) contradicts minimality by
\eqref{eq:up}. Thus (1) implies (3).
If \(p=r\), the recovered \(r\) blocks exhaust the rank, and
the remainder intertwines. The converse follows by direct sum.
\end{proof}

\begin{cor}[Strict gaps at all positive degrees]\label{cor:cheb}
Let \(T_k\) denote the Chebyshev polynomial of the first kind.
For each \(m\ge1\), put \(f_m(x)=T_{2m+1}(2x-1)-x^m\).
Then \(E_m(f_m)=1\) and for every fixed \(r,p\) in \eqref{eq:index},
\[
 \OM_{r,rm+p}(f_m)<2 .
\]
\end{cor}
\begin{proof}
The \(2m+2\) extrema certify \(R(x)=-x^m\) and are the complete
contact set. Both \(A_*^m\) and \(B_*^m\) are positive contractions,
so their difference has norm at most one. Its trace is strictly
positive by interlacing. Thus the rational update has an eigenvalue
in \([-1,0)\), violating condition (4).
\end{proof}

The strict inequality concerns the supremum over all dimensions.
We make no claim of a uniform deficit in \(r\).

\begin{ex}[Return to equality at a sharp threshold]\label{ex:return}
Keep the same contacts and put
\(f_{m,\lambda}(x)=T_{2m+1}(2x-1)-\lambda x^m\) for \(\lambda>0\).
The best fraction is still given by the second term, with error one.
Let \(\tau_m\) be the smallest strictly positive eigenvalue of
\(A_*^m-B_*^m\), which exists by the trace argument. Condition (4)
of Theorem~\ref{thm:criterion} gives the precise threshold
\[
 \OM_{r,rm+p}(f_{m,\lambda})=2
 \quad\Longleftrightarrow\quad \lambda\ge 4/\tau_m .
\]
For \(m=1\) the contacts are \(0,1/4,3/4,1\) and
\(\tau_1=1/2\). The two model eigenvalues are \(2,2-\lambda/2\).
The smaller singular value is
\(\min\{2,\abs{2-\lambda/2}\}\). By Theorem~\ref{thm:criterion},
this single test yields a strict gap for \(0<\lambda<8\) at
every fixed \(r,p\), followed by equality for every \(\lambda\ge8\).
For \(r=p=1\), the equality case already occurs with \(X=I_2\)
and the strict gap holds even when arbitrary contractions are allowed.
The fixed rule has worst-case error \(2\) even on scalar pairs, as
the residual takes both endpoint values \(-1\) and \(1\). At \(\lambda=0\) the model itself gives
\(2I\), although the best fraction has dropped in degree.
\end{ex}

\subsection{Two consequences of stability}

At \(p=r\) the nonzero singular values of the input in an exact
extremizer are all \(d_*\). Under Theorem~\ref{thm:stability}, with
\(\zeta\) from \eqref{eq:loss}, one has more generally
\begin{equation}\label{eq:input}
 \max_{1\le i\le r}\abs{s_i(D)-d_*}\le C'\zeta .
\end{equation}
Indeed, the selected left and right columns approximately intertwine
the data and their adjoints. In bases starting with the \(r\)
nonzero singular directions of the model input on each side, the
leading block of \(D\) is \(d_*I_r+O(\zeta)\) and the two
off-diagonal blocks are \(O(\zeta)\). The leading block is invertible
for small \(\eps\). The rank bound forces its Schur complement to
vanish, so the lower-right block is \(O(\zeta^2)\). The singular
value perturbation inequality gives \eqref{eq:input}.

For operator monotone \(f\), \(m\ge1\) and \(E_m(f)>0\), the exponent
\(1/2\) for unitary \(X\) is optimal. Move the interior node \(b_1\)
by a small real \(\tau\ne0\), fixing all other nodes, and reconstruct
\eqref{eq:model} with the perturbed nodes. The \(a\)-spectrum stays
fixed. The rational update remains positive, and \(e'(b_1)=0\)
gives a least output singular value at least \(\delta-O(\tau^2)\).
With \(r=p=1\) and \(X=I\), the right model isometry is unitary
in this dimension. Spectral variation forces distance at least
\(\abs{\tau}\) to the original \(B_*\). The reversed orientation has
distance bounded away from zero since the two fixed spectra are
disjoint. This excludes any larger exponent in the unitary case.

\section{Which scalar rules preserve the rank budget?}\label{sec:rules}

Let \(\mathcal U_{r,m}\) consist of the bounded real Borel functions \(g\)
on \(I\) for which \(\rank Y_g\le rm\) for every admissible triple
with \(\rank D\le r\). The point values matter because scalar spectra
are allowed. We use the classical relation of divided differences
to rational interpolation, for which see Antoulas and Anderson
\cite{AA}.

\begin{thm}[Universal rules]\label{thm:rules}
For every \(r\ge1\), \(g\in\mathcal U_{r,m}\) if and only if \(g\)
agrees with a reduced real rational function of degree \(d\),
without poles on \(I\), except at \(s\) distinct points, where
\(d+s\le m\). Constants have degree zero.
For every real continuous \(f\),
\begin{equation}\label{eq:minimax}
 \inf_{g\in\mathcal U_{r,m}}\ \sup_{\rank D\le r}
     \norm{Y_f-Y_g}=2E_m(f).
\end{equation}
For operator monotone \(f\) the minimizing rules are the best
rational approximant plus an arbitrary constant.
\end{thm}
\begin{proof}
Take disjoint finite sets \(\{x_i\}\), \(\{y_j\}\) in \(I\).
Use \(A=\diag(x_i),B=\diag(y_j)\) and
\(X_{ij}=\lambda/(x_i-y_j)\) with \(\lambda>0\) small enough for
contractivity. The input has rank one. Taking \(r\) copies shows
that every matrix
\[
 \left[\frac{g(x_i)-g(y_j)}{x_i-y_j}\right]_{ij}
\]
has rank at most \(m\). Fix \(m+1\) distinct \(y_j\). The columns
as functions on the complement of these nodes have a common
nontrivial real dependence \(c\). Otherwise their row vectors would
span \(\R^{m+1}\), witnessed by finitely many points. Set
\[
 Q(x)=\sum_j c_j\prod_{k\ne j}(x-y_k),\qquad
 P(x)=\sum_j c_jg(y_j)\prod_{k\ne j}(x-y_k).
\]
Then \(Q\ne0\), as evaluation at the \(y_j\) shows. The equality
\(Qg=P\) holds off the nodes by dependence and on the nodes by
evaluation. Cancel common factors. Boundedness on the complement
of finitely many points precludes any residual pole on \(I\).
Each exceptional value requires a distinct zero of the cancelled
factor, so \(d+s\le m\). If \(P=0\) the same conclusion follows
by taking \(Q\) as the cancelled factor.

For the converse it remains to bound the contribution of the
indicator of \(\{\lambda\}\). Decompose each space into its
\(\lambda\)-eigenspace and the orthogonal complement. In these
coordinates, writing \(A',B'\) for the complementary restrictions,
\[
 D=\begin{pmatrix}
  0 &-X_{12}(B'-\lambda I)\\
  (A'-\lambda I)X_{21}& *
 \end{pmatrix},\qquad
 Y_{\mathbf1_{\{\lambda\}}}=
 \begin{pmatrix}0&X_{12}\\-X_{21}&0\end{pmatrix}.
\]
The lower-left block of \(D\) has rank \(\rank X_{21}\) by
injectivity. Its upper-right block has rank \(\rank X_{12}\)
because \(B'-\lambda I\) has dense range and this block has finite
rank. Projecting the range of \(D\) onto the first summand and
counting the kernel of this projection gives
\(\rank D\ge\rank X_{12}+\rank X_{21}\).
Add \eqref{eq:rank} and the \(s\) point contributions.

For any bounded real Borel function \(h\) the scalar tests and subtraction of the
midpoint of its range give
\[
 \sup_{\rank D\le r}\norm{Y_h}=\sup_I h-\inf_I h=\osc_I h .
\]
For \(g\) equal to \(R_0\) off a finite set,
\(\osc_I(f-g)\ge\osc_I(f-R_0)\) by continuity on the dense
complement. Centering \(f-R_0\) gives
\(\osc_I(f-R_0)\ge 2E_m(f)\), and a best fraction attains the
bound. If \(f\) is operator monotone and \(E_m(f)>0\), equality
forces the centered rational rule to be the unique full-degree
approximant of Proposition~\ref{prop:scalar}. There is no remaining
degree for an exception. When \(E_m(f)=0\) equality simply means
that \(f-g\) is constant.
\end{proof}

In particular for operator monotone \(f\), the value in
\eqref{eq:minimax} equals
\[
 \sup_{\rank D\le r}\ \inf_{\rank K\le rm}\norm{Y_f-K}.
\]
This compares worst-case errors at fixed output rank.
Corollary~\ref{cor:cheb} gives a strict advantage to input-dependent
approximation for other continuous functions.

\subsection*{Verification files}
The instructions in \texttt{anc/README.txt} cover five calculations
and an additional check of the opening table. The file
\texttt{anc/replay.txt} records the five checks, including the
threshold calculation in \texttt{anc/return\_test.py}.
The program \texttt{anc/two\_examples.py} verifies both
matrix pairs in the opening table. Its output is recorded in
\texttt{anc/two\_examples.txt}.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected its scope for the Complex Geometry of Integers series. He approved the two opening examples of rank-one updates, the emphasis on the threshold at eight and the inclusion of the verification programs and logs.

OpenAI's ChatGPT and Codex assisted with mathematical development, including the paired singular-frame argument, the finite test and the treatment of exceptional point values. They also assisted with proof review, comparison with prior work, verification code and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.


\begin{thebibliography}{99}
\raggedright
\bibitem{AA}
A. C. Antoulas and B. Anderson, On the scalar rational interpolation
problem, \emph{IMA J. Math. Control Inform.} \textbf{3} (1986),
61--88. \doi{10.1093/imamci/3.2-3.61}.

\bibitem{BCKS}
B. Beckermann, A. Cortinovis, D. Kressner and M. Schweitzer,
Low-rank updates of matrix functions II: Rational Krylov methods,
\arxiv{2008.11501v1} (2020).

\bibitem{BT}
B. Beckermann and A. Townsend, On the singular values of matrices
with displacement structure, \arxiv{1609.09494v1} (2016).

\bibitem{BV}
D. S. Bernstein and C. F. Van Loan, Rational matrix functions and
rank-1 updates, \emph{SIAM J. Matrix Anal. Appl.} \textbf{22} (2000),
145--154. \doi{10.1137/S0895479898333636}.

\bibitem{Braess}
D. Braess, \emph{Nonlinear Approximation Theory}, Springer, Berlin,
1986. \doi{10.1007/978-3-642-61609-9}.

\bibitem{Ch}
P. Chansangiam, Integral representations and decompositions of
operator monotone functions on the nonnegative reals,
\arxiv{1304.7936v1} (2013).

\bibitem{FF}
O. Faust and H. Fawzi, Rational approximations of operator monotone
and operator convex functions, \arxiv{2305.12405v1} (2023).

\bibitem{Stahl}
H. Stahl, Best uniform rational approximation of \(x^\alpha\) on
\([0,1]\), \emph{Bull. Amer. Math. Soc. (N.S.)} \textbf{28} (1993),
116--122. \arxiv{math/9301217}.
\end{thebibliography}
\end{document}